\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[letterpaper,left=1.05in,right=1.05in,top=1in,bottom=1in,headheight=15pt,headsep=17pt,footskip=27pt]{geometry}
\usepackage{microtype,graphicx,booktabs,xcolor}
\definecolor{link}{HTML}{145476}
\definecolor{muted}{HTML}{475762}
\usepackage[colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,pdftitle={Total-payoff games in polynomial time},pdfauthor={aravindkarthigeyan},pdfsubject={Resets, extremal prices, and optimal positional strategies}]{hyperref}
\title{Total-payoff games in polynomial time}
\author{aravindkarthigeyan}
\date{24 December 2026}
\makeatletter
\newcommand{\draftheading}{%
  {\LARGE\bfseries \@title\par}
  \vspace{8pt}
  {\large Resets and extremal prices\par}
  \vspace{9pt}
  {\small\color{muted}Contributor \enspace \href{https://github.com/aravindkarthigeyan}{\@author}\quad
    \textperiodcentered\quad Research draft \quad \@date}}
\def\ps@paper{\let\@oddfoot\@empty\let\@evenfoot\@empty
  \def\@oddhead{\vbox{\hbox to\textwidth{\small\color{muted}\itshape\leftmark\hfill\normalfont\small\thepage}\vskip5pt\hrule height .3pt}}
  \let\@evenhead\@oddhead}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\TP}{\operatorname{TP}}
\newcommand{\MP}{\operatorname{MP}}
\newcommand{\opt}{\operatorname{opt}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\cname}[1]{\texttt{\small #1}}
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\newcommand{\pp}{\mathsf{P}}
\newcommand{\source}[2]{\href{https://github.com/openai/math/blob/main/preprints/#1/paper.pdf}{\emph{#2}}}
\newcommand{\pinned}[2]{\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/Optimization/LinearProgramming/#1.lean}{\texttt{#2}}}
\begin{document}
\thispagestyle{plain}
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{4pt}
\setlength{\belowdisplayshortskip}{4pt}
\begin{center}
\draftheading
\end{center}
\begin{abstract}
We reduce a total-payoff threshold at a specified start to a single mean-payoff
game with $3n$ vertices and $m+4n$ edges. Max can pay to pass a vertex without
giving Min the option to reset. This lets a play recover from a finite loss while
making a recurrent deficit detectable by a cycle average. The reduction preserves
the winning positional policies of both players up to the choices at the added
vertices. We give a direct polynomial-time implementation using extremal sign
recovery. One scan of the outgoing edges answers a price query.
We also compute exact values and one optimal policy per player for all starts.
A separate compression argument gives a strongly polynomial arithmetic bound for
rational rewards. We specify which parts of the argument are checked in Lean.
\end{abstract}

\section{Introduction}
A play takes an edge of weight $-1$, then an edge of weight $1$, and then
loops forever at weight zero. Its total payoff is zero. Allowing Min to restart
the play after any move changes the answer. Min can repeat the first loss
forever. A reduction by resets must give Max a way to pass the first deficit.
It must also prevent Max from passing the same deficit on every lap.

Let $G$ be a finite directed graph with $n\ge1$ vertices, $m$ listed edges,
and at least one outgoing edge at every vertex. Each vertex belongs to Max or
Min. Its owner chooses the next edge, and both players observe the moves.
Parallel edges are allowed. For integer rewards $w$ and threshold $k\in\Z$ put
\[
 S_0=0,\qquad S_t=\sum_{j=0}^{t-1}w(e_j),\qquad
 \TP=\liminf_{t\to\infty}S_t,\qquad
 \MP=\liminf_{t\to\infty} S_t/t .
\]
Max wants $\TP\ge k$ and Min wants $\TP<k$. A strategy may depend on
the entire history. A positional policy selects one edge at each vertex
the player owns. A pair is optimal at a start of value $x$ if Max can
guarantee $\TP\ge x$ and Min can guarantee $\TP\le x$ using their
respective policies, with the usual order on the extended integers.

\begin{theorem}[Total payoff]\label{thm:main}
For explicit arenas with binary integer rewards, the problem of deciding
whether Max can force $\TP\ge k$ from $s$ belongs to $\pp$.
A deterministic polynomial-time algorithm computes the value in
$\Z\cup\{-\infty,+\infty\}$ at every vertex and two positional policies,
each optimal from every start against arbitrary opposing strategies.
\end{theorem}

\noindent
The threshold result has two proofs once the reduction is in place. One can
invoke a mean-payoff algorithm directly. We also show how to answer the
price queries underlying such algorithms using only integer comparisons
on the expanded graph. The second proof gives the formal decision theorem.

\newpage
\section{The reset game}\label{sec:reset}
Let $h=(n+1)^2$ and $L=2h$. Keep every original vertex with its owner.
For each destination $u$ add a vertex $A_u$ owned by Max and a vertex
$B_u$ owned by Min. Replace $v\xrightarrow{w}u$ by
$v\xrightarrow{Lw} A_u$. The four additional edges for $u$ are shown
in Figure~\ref{fig:gate}. The start in the expanded game $H=H(G,s,k)$ is $s$.
Max's objective in $H$ is $\MP\ge0$.

\begin{center}
\includegraphics[width=.94\linewidth]{gate.pdf}
\par\smallskip
\begin{minipage}{.96\linewidth}\small
\refstepcounter{figure}\label{fig:gate}\textbf{Figure \thefigure.}
All moves with destination $u$ share the same two new vertices.
A bypass costs $n$. An offer lets Min choose between continuing with a
bonus of one and returning to $s$ with reward $L/2-Lk$.
\end{minipage}
\end{center}

\begin{theorem}[Reset reduction]\label{thm:reset}
The winner at $(G,s,k)$ is the winner at $(H,s,0)$ for mean payoff.
For either player, a positional policy wins in $G$ if and only if it has a
winning extension in $H$. The arena $H$ has $3n$ vertices and $m+4n$ edges.
Every nonempty vertex-disjoint union of simple cycles has nonzero total weight.
\end{theorem}

\topic{A transient loss.}
In the opening example write the three vertices as $s,u,v$, with the loop
at $v$. We have $L=32$. Bypass at $u$ and offer at $v$. For $k=0$ the
first return to $s$ through $v$ has weight $-32-3+32+16=13$.
Every extra lap through $v$ adds one. For $k=1$ the same first return has
weight $-19$. Offering earlier lets Min return after the initial loss, and
bypassing at $v$ forever gives a negative cycle. The two thresholds have
different winners although the original limiting average is zero.

\topic{Cycle accounting.}
In a disjoint union as in Theorem~\ref{thm:reset}, let $a$ count visits to
original vertices, $b$ bypasses and $r$ resets. Every cycle visits an original
vertex, so $1\le a\le n$. All resets enter $s$, so $r\le1$.
There are $a-b-r$ continuations. For some $z\in\Z$ the total is
\begin{equation}\label{eq:nonzero}
 h(2z+r)+a-r-(n+1)b .
\end{equation}
Here $z$ is the sum of the unscaled original rewards less $rk$. The last
three terms together have absolute value below $h$. Vanishing would force
$r=z=0$ and $a=(n+1)b$, impossible. Counting the new vertices and edges
gives the two size claims.

\topic{Earlier constructions.}
Bouyer et al.~\cite{energy} and OpenAI~\cite[Section 8]{det} give Min
return edges to test a fixed energy credit. A single deficit can refute
that objective. For total payoff, Brihaye et al.~\cite{total} let Min
propose stopping and allow a bounded number of vetoes by Max. Their
value algorithm takes $O(n^4mW^2)$ time for maximum reward magnitude
$W$. Here the price of each bypass replaces the bound on their number.

\newpage
\section{Certificates for mean payoff}\label{sec:cert}
We prove the winner statement directly against arbitrary histories.
We will use the same certificates a second time to justify the price queries.
The finite box argument is related to the subsolutions in
\cite[Section 2]{rand} and \cite[Section 2]{det}.

Consider any arena on $N$ vertices with integer rewards $w_e$, start $a$, and an
integer $M>N$. Put $g_e=Mw_e+1$. For a vector $x$ define
\[
 F_i^g(x)=\opt_{e:i\to j}(g_e+x_j),
\]
where the owner takes the maximum at a Max vertex and the minimum at a
Min vertex. An edge is \emph{allowed} by a policy if the policy selects it
or the opponent owns its source. A certificate gives a positional policy,
a set $U$ containing $a$ and closed under allowed edges, and integers
$x_i$ satisfying, on every allowed edge $e:i\to j$ in $U$,
\begin{equation}\label{eq:cert}
 x_i\le g_e+x_j\quad\text{for a Max certificate},\qquad
 x_i\ge g_e+x_j\quad\text{for a Min certificate}.
\end{equation}

\begin{lemma}[A bounded potential]\label{lem:box}
If $|g_e|\le B$ for an integer $B\ge1$, one player has a certificate with
$0\le x_i\le NB+1$.
\end{lemma}
\begin{proof}
In the integer box $[0,NB+1]^N$ take the greatest vector satisfying
$x_i\le F_i^g(x)$ whenever $x_i>0$. Zero qualifies and coordinatewise
maxima preserve the condition by monotonicity. At each $x_i<NB+1$ we
also have $x_i\ge F_i^g(x)$. Otherwise raising just this coordinate by one
preserves every required inequality.

One of the $N+1$ intervals $(c,c+B]$ with $c=0,B,\ldots,NB$ contains
no coordinate. On the upper side $x_i>c$, choose maximizing edges for
Max. Every allowed edge satisfies the first inequality in~\eqref{eq:cert},
hence $x_j\ge x_i-B>c$. On the lower side $x_i\le c$, choose minimizing
edges for Min. The second inequality gives $x_j\le c+B$ and the empty
interval gives $x_j\le c$. Use the side containing $a$.
\end{proof}

\begin{lemma}[Bounded drift]\label{lem:drift}
Suppose the integers $Y_t$ occupy at most $N$ residue classes modulo $Q>0$.
If $Y_{t+1}\le Y_t+d$, $d\ge0$ and $Nd<Q$, then for $j\ge i$,
$Y_j\le Y_i+(N-1)d$.
\end{lemma}
\begin{proof}
The case $d=0$ is immediate. A larger rise would cross each of
$Y_i+rd$ for $0\le r<N$. The first value strictly above that level
lies in $(Y_i+rd,Y_i+(r+1)d]$. Together with $Y_i$ these are $N+1$
distinct integers in an interval of length $Nd<Q$.
\end{proof}

\topic{Soundness.}
Follow a certificate and put $Y_t=MS_t+x_{v_t}$. For Max, $Y$ drops
by at most one per move, so Lemma~\ref{lem:drift} applied to $-Y$ bounds
the drop over the whole play by $N-1$. The scores are bounded below.
For Min, $Y_t\le Y_0-t$, hence $\limsup S_t/t\le-1/M$. Opposite winning
strategies are impossible since playing them together gives a common play.
Thus the winner has a certificate for every $M>N$. The proof uses
the greatest vector in a box only to establish existence. Iterating over
the box could cost exponentially many steps in the bit length of $B$.

\newpage
\section{Why the reset game works}\label{sec:proof}
Use Lemma~\ref{lem:box} on $H$ with $M=3n+1$. Project the certificate
policy onto the original vertices by undoing the encoding of the selected
edges. Consider any original play following this policy. An original
vertex reached along the play stays in the certificate region. Indeed,
the edge to $A_u$ is allowed. For Max we can then follow the chosen bypass
or the offer followed by continuation. For Min the bypass is always allowed.
Each of these paths reaches $u$.

Write $Q=ML$, $x_v$ for the potential at the original copy of $v$, and
$Y_t=QS_t+x_{v_t}$. The $S_t$ here are the scores of the \emph{original}
play. In particular $Y_0=x_s$. The $Y_t$ have at most $n$ residues
modulo $Q$. We will use
\begin{equation}\label{eq:margins}
 \begin{split}
 n(M+3)&<Q, \qquad (n-1)(M+3)<Mn-2,\\
 (n-1)(M+3)+3&<Q/2,\qquad n(Mn)<Q/2 .
 \end{split}
\end{equation}
These follow by substituting $M=3n+1$ and $Q=2M(n+1)^2$.

\topic{Max's certificate.}
Add the inequalities~\eqref{eq:cert} along the available routes for move
$t+1$. A bypass gives $Y_{t+1}\ge Y_t+Mn-2$. An offer makes both
outcomes available to Min and gives
\begin{equation}\label{eq:max}
 Y_{t+1}\ge Y_t-(M+3),\qquad
 Y_t\le Y_0+Q(S_{t+1}-k)+Q/2+3 .
\end{equation}
For instance, along the reset route we add three certificate inequalities
and cancel the potentials at $A_u$ and $B_u$. This yields
\[
 x_{v_t}\le Qw(e_t)+M(h-Lk)+3+x_s .
\]
Adding $QS_t$ gives the second inequality in~\eqref{eq:max}. The integers
$2$ and $3$ count the expanded edges, each carrying a unit perturbation.
In either case $Y$ drops by at most $M+3$ per move.
By Lemma~\ref{lem:drift} applied to $-Y$, the drop on any interval is at most
$D=(n-1)(M+3)$.

Suppose $S_{t+1}<k$. Integrality makes the second bound
in~\eqref{eq:max} at most $Y_0-Q/2+3<Y_0-D$. This is impossible, so
Max bypassed. Every $j>t$ therefore satisfies
\[
 Y_j\ge Y_{t+1}-D\ge Y_t+Mn-2-D>Y_t .
\]
At such times $t$ we also have $Y_t<Y_{t+1}\le Q(k-1)+\max_v x_v$.
A strictly increasing sequence of integers bounded above is finite. Thus only
finitely many arrivals have score below $k$.

\topic{Min's certificate.}
The bypass inequality gives $Y_{t+1}\le Y_t+Mn$ at every step. By
Lemma~\ref{lem:drift}, $Y_t\le Y_0+(n-1)Mn<Y_0+Q/2$. Testing the
offer at $A_u$ with Min's prescribed response gives one of
\begin{equation}\label{eq:min}
 Y_{t+1}+M+3\le Y_t,\qquad
 Y_0+Q(S_{t+1}-k)+Q/2+3\le Y_t .
\end{equation}
Both the bypass and the offer must be tested because Max controls $A_u$.
If $S_{t+1}\ge k$ the reset inequality is impossible. A permanently high
tail would force $Y$ to decrease strictly forever while bounded below by
$Qk+\min_v x_v$. This proves Min's claim.

In either case the certificate gives the same winner in both arenas.
Uniqueness against arbitrary strategies follows by playing any two
opposed strategies together.

\newpage
\section{Policies and the converse reduction}\label{sec:policies}
\topic{Projection and extension.}
Suppose a particular positional policy wins in $H$. Delete all other
choices of its player, including at the new vertices. The winning player
remains the same. Lemma~\ref{lem:box} now gives a certificate using the
prescribed moves. Restoring the deleted choices leaves the allowed edges
unchanged under this policy, so Section~\ref{sec:proof} proves that its
projection wins.

Conversely, fix a winning policy in $G$ and restrict its player's choices
to that policy. Apply the reset construction to this restricted game.
The winner is unchanged, and the winning positional policy in its reset
game supplies the additional choices at the gates. Restoring the original
edge lists preserves the win. This completes Theorem~\ref{thm:reset}.

\begin{proposition}[An explicit extension for Max]\label{prop:explicit}
Fix a winning Max policy in $G$ and keep all Min edges. Let $d^+(u)$ be
the least weight of a \emph{nonempty} walk from $s$ to $u$ in this graph,
or $+\infty$ when there is none. Offer at $A_u$ precisely when
$d^+(u)\ge k$. These choices win the reset game.
\end{proposition}
\begin{proof}
Every reachable cycle has nonnegative weight, since Min could otherwise
repeat a negative one. The distances exist and can be found by computing
ordinary shortest distances from $s$ on the reachable graph and adding
one last edge. A reachable vertex on a zero-weight cycle has
$d^+(u)\ge k$, since a lower arrival could recur on every lap.

It suffices to check reachable simple cycles in the expanded policy graph.
A cycle with a reset can be read starting at $s$, ending with that reset.
The projected walk ends at an offered vertex and has weight at least $k$.
Its scaled contribution covers the $-Lk$ term. At most $n$ bypasses
can occur, leaving at least $h-n^2>0$. A cycle without a reset projects to a
simple cycle. A positive original sum leaves at least $L-n^2>0$.
On a zero cycle every arrival is offered and continued, gaining one per move.
Deleting completed cycles from any finite prefix leaves a simple path
of bounded weight. This gives nonnegative lower mean on every play.
\end{proof}

\begin{proposition}[Reverse reduction]\label{prop:reverse}
Replace each reward in an $n$-vertex arena by $(n+1)w_e+1$.
The winner for $\MP\ge0$ in the original game wins the total-payoff
threshold zero in the transformed game.
\end{proposition}
\begin{proof}
Take a certificate with $M=n+1$. The adjusted transformed score
$Z_t=(n+1)S_t+t+x_{v_t}$ is nondecreasing for Max and nonincreasing
for Min. It cannot be constant on any $n+1$ successive positions.
Two positions there have the same vertex, yet their time indices differ
by a nonzero number smaller than $n+1$, contradicting equality modulo
$n+1$. Hence $Z_t$ tends to the appropriate infinity. The potential
is bounded, so the transformed score does too.
\end{proof}

\noindent
This is the positive perturbation used to separate zero from negative
cycle sums in \cite[Lemma 12]{windows} and \cite[Section 2]{det}.
The explicit distance rule above is an additional argument. The formal
extension theorem uses restriction alone.

\newpage
\section{One extremal sign instance}\label{sec:sign}
Theorem~\ref{thm:reset} and a polynomial mean-payoff algorithm
\cite[Theorem 11]{lp} already give the decision part of Theorem~\ref{thm:main}.
We now give a direct implementation using the price theorem of the same
work. It neither computes a discounted game nor searches the potential box.

\topic{The oracle problem.}
The public data are $N,R\ge1$ and an anchor $a\in[N]$.
A hidden explanation consists of a sign $\sigma\in\{+1,-1\}$, a set
$U\subseteq[N]$ containing $a$, and costs $c_i\in\{0,\ldots,R\}$
for $i\in U$. A query names $i$ and a rational vector $p$.
An answer must equal $\sigma$ whenever
\begin{equation}\label{eq:minimizer}
 i\in U,\qquad c_i+\sigma p_i=\min_{j\in U}(c_j+\sigma p_j).
\end{equation}
Every tied minimizer is covered. Other answers are unrestricted.

\begin{theorem}[Extremal sign recovery {\cite{lp,lean}}]\label{thm:external}
A deterministic algorithm recovers the sign of every explanation
consistent with its transcript, in bit time polynomial in $N$ and
$\log(R+1)$, counting all communication.
\end{theorem}

\noindent
The pinned formal statement \cite{lean} uses single-coordinate queries.
For clarity, the public vector formulation \cite[Theorem 2]{lp} suffices
as well. Answer a vector query by evaluating all $N$ coordinates. Give
each active slot $(i,\sigma)$ demand $a_i=R+1-c_i$ with bound $R+1$.
The maximizers of $a_i-\sigma p_i$ are precisely~\eqref{eq:minimizer}.
Thus every maximizer with nonnegative surplus is labelled correctly.
The theorem returns a vector $z$ with $\sigma z_a\ge a_a\ge1$.

\topic{The public comparison.}
For an $N$-vertex mean-payoff arena and an integer bound $U_0\ge |w_e|$ on all edges, put
\[
 m_0=N+1,\qquad B=5m_0U_0+1,\qquad R=5(NB+1).
\]
Write $y_j=\floor{p_j}$. Return $+1$ exactly when
\begin{equation}\label{eq:reply}
 y_i\ \le\ \opt_{e:i\to j}\bigl(5m_0w_e+3+y_j\bigr).
\end{equation}
The test uses only the input and the query. In particular, it uses none of
$U,c,\sigma$.

\begin{lemma}[Two margins]\label{lem:sign}
For every query, rule~\eqref{eq:reply} is consistent with a single fixed
explanation whose sign is positive if Max wins from $a$ and negative if Min wins.
\end{lemma}
\begin{proof}
If Max wins, use the region and potential from Lemma~\ref{lem:box} with
$M=5m_0$. Set $c_i=R-x_i$. At a minimizer, $p_i-x_i\le p_j-x_j$ for
every active $j$. Taking floors preserves the inequality with these integer
offsets. On every allowed edge from $i$ this gives
\[
 y_i\le x_i-x_j+y_j\le5m_0w_e+1+y_j .
\]
At a Max vertex one such edge suffices. At a Min vertex all edges qualify.

If Min wins, use $M=m_0$ and $c_i=5x_i$. These costs too lie in $[0,R]$.
Now $p_i-5x_i\ge p_j-5x_j$ and on allowed edges
$y_i\ge5m_0w_e+5+y_j$. At Max this holds for every edge and at Min
for a selected edge. It forces a negative answer. The public offset $3$
lies strictly between $1$ and $5$.
\end{proof}

\newpage
\section{The algorithm and its bit cost}\label{sec:time}
\noindent
The decision procedure uses the same public comparison for every reply,
including replies to adaptively chosen queries.
\begin{center}
\begin{minipage}{.98\linewidth}
\hrule\smallskip
\textbf{Algorithm 1.} \textsc{Threshold}$(G,s,k)$
\smallskip\hrule\smallskip
\begin{tabular}{@{}r@{\hspace{9pt}}p{.918\linewidth}@{}}
1 & Construct $H(G,s,k)$ and set $N=3n$. Use $U_0=2^{2d+b+1}-1$
for the widths below and compute $R$ as in Section~\ref{sec:sign}.\\
2 & Run extremal sign recovery with dimension $N$, bound $R$ and anchor $s$.\\
3 & For a query $(i,p)$, test $\floor{p_i}\le 5(N+1)w_e+3+\floor{p_j}$
for each outgoing $e:i\to j$ of $H$. Return the disjunction at Max
vertices and the conjunction at Min vertices.\\
4 & Accept precisely when the recovered sign is positive.
\end{tabular}
\smallskip\hrule
\end{minipage}
\end{center}
\noindent
Theorem~\ref{thm:reset} identifies the required winner.
Lemma~\ref{lem:sign} supplies a common explanation for the whole transcript,
so Theorem~\ref{thm:external} proves correctness. An explanation witnesses
correctness even if the algorithm never identifies any of its active vertices
other than the anchor.

\topic{Encoding.}
Declare widths $d,b$ by $1^d0$ and $1^b0$. Record the $d$-bit vertex
count $n$, $n$ owner bits, a $d$-bit start, the signed threshold and
then the edge records through the end of the word. Each record uses two
$d$-bit indices and a signed reward. Integers use little-endian magnitudes
and signed fields have a separate leading sign bit and $b$ magnitude bits.
Indices start at zero. A one denotes Max in an owner field and a negative
number in a sign field. Negative zero is forbidden. The word length is
\begin{equation}\label{eq:length}
 T=3d+2b+n+3+m(2d+b+1).
\end{equation}
Reject malformed fields, missing owners, out-of-range endpoints or starts,
and vertices without an exit. Check $n\le T$ before looping over vertices,
so even a false count cannot cause exponential work.

\topic{Size.}
Since $n+1\le2^d$ and $|w_e|,|k|<2^b$, the expanded widths
$d'=d+2$, $b'=2d+b+1$ suffice. We may use $U_0=2^{b'}-1$.
There are at most $5m$ rows and the row width grows by a factor at most
six. By~\eqref{eq:length} the table length $H_0$ is at most $30T$.
The radius satisfies $\floor{\log_2(R+1)}\le 2d'+b'+5=4d+b+10$.
The reverse transformation uses widths $d,d+b+1$ and at most $2T$ bits.

\topic{Simulation.}
The fixed bit program in \cite{lean} has time and communication bounded by
$K=C(11(T+1))^\alpha$ for absolute constants $C,\alpha$. A multitape machine
can first validate the word and construct the table with polynomially many
scans. The initial program input has $O(T)$ bits. The finitely many stacks
and message buffer need $O(T+K)$ cells. Each query has at most $K$ bits.
Rescan the packet for the two prices at each edge. Signed long division
with flooring, multiplication, and comparison use $O((T+K+1)^2)$ bit
operations per pair of operands. Even allowing $O((T+K+1)^4)$ steps per
query covers scanning and arithmetic. There are at most $K$ queries.
This proves polynomial bit time including the local work.

\newpage
\section{All values and two optimal policies}\label{sec:values}
The threshold algorithm answers a question at a single start. To recover a
policy valid at every start one must preserve several guarantees at once.
A new source lets us test them in one call.

\begin{lemma}[Two tests for infinity]\label{lem:infty}
Let $W=\max_e |w_e|$ and $D=nW$. Any positional Max policy winning
at $D+1$ wins at every integer threshold. Any positional Min policy
winning at $-D$ wins at every integer threshold, in the sense of spoiling it.
\end{lemma}
\begin{proof}
Fix Max's policy and leave all Min edges. A reachable negative cycle lets
Min drive the score to $-\infty$. A reachable zero simple cycle can be entered
along a simple path of weight at most $(n-1)W$ and repeated, contradicting
the guarantee at $D+1$. Hence all reachable simple cycles have strictly
positive integer weight. Erasing cycles from a prefix of length $t$ removes
at least $(t-n+1)/n$ simple cycles, leaving a path of at most $n-1$ edges.
Scores tend to $+\infty$.

With Min's policy fixed, a reachable positive cycle would let Max exceed
every threshold eventually. If a zero simple cycle is reachable, Max can
take a simple path to its first vertex on the cycle and then repeat the cycle.
Every phase of the first lap before the repeated vertex has a prefix of
length at most $n-1$, since the entering path and the cycle meet only at
entry. The recurring scores are at least $-(n-1)W$. This contradicts
Min's guarantee. All reachable simple cycles are therefore negative, and
cycle erasure gives divergence to $-\infty$.
\end{proof}

\topic{Exact values.}
Test $D+1$ and $-D$. If neither infinity occurs, Max wins at $-D$ and
Min at $D+1$. Bisect the interval until Max wins at $x$ and Min at $x+1$.
Integrality makes $x$ the value. At most
$\floor{\log_2(2D+1)}+3$ threshold calls suffice per start, also for $W=0$.
The slightly wider interval than the bound in \cite{total} simplifies
the two endpoint tests.

\topic{One source for all demands.}
For each player separately form the following list. An entry for Max means
force $\TP\ge k_v$, and an entry for Min means force $\TP<k_v$.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Value at $v$ & $-\infty$ & finite $x$ & $+\infty$\\
\midrule
Max's threshold $k_v$ & omit & $x$ & $D+1$\\
Min's threshold $k_v$ & $-D$ & $x+1$ & omit\\
\bottomrule
\end{tabular}
\end{center}
\noindent
For a nonempty list, give the opponent a new source with edges of weight
$-k_v$ to the listed vertices. At threshold zero the chosen player can win
by remembering the opponent's choice and following the strategy for that
vertex. Theorem~\ref{thm:reset} and Section~\ref{sec:proof} give a positional
win instead. Restriction to $G$ meets all the demands at once. The omitted
starts need no guarantee, and an empty list permits any legal policy.

\topic{Why the demands must be kept together.}
At two Max vertices, allow a free move to the other vertex or an exit
of reward one to a vertex with a zero loop. Both values are one.
Either free move belongs to an optimal policy if the other vertex exits.
Choosing both free moves gives payoff zero from both starts. This is why
the recovery procedure below tests each restriction with all earlier
restrictions still in force.

\newpage
\section{Extracting policies and compressing rewards}\label{sec:compress}
\begin{proposition}[Policy recovery]\label{prop:recover}
After finding all values, at most
$\sum_{v\in V}\ceil{\log_2 \deg^+(v)}$
additional threshold calls suffice to compute a pair of uniformly optimal
positional policies.
\end{proposition}
\begin{proof}
For each player use a fresh copy of the source game in
Section~\ref{sec:values}. Skip a player with an empty list. At a vertex of
this player with at least two moves left, split the moves into two parts as evenly
as possible. Test whether the player still wins from the source when
restricted to the first part. On success keep it. On failure keep the other
part. Indeed, a positional winning policy before the test selects an edge
in one of the two parts, and it remains winning when that part is kept.
Continue to a singleton at every vertex of this player. The opponent's
choices have remained unrestricted. Each original vertex is processed
in just one of the two copies.
\end{proof}

All calls use at most $n+1$ original vertices before expansion and at most
$m+n$ original edges. The new rewards have $O(\log(nW+2))$ bits.
Together with Algorithm~1 and the value search, this proves
Theorem~\ref{thm:main}.

\begin{corollary}[Rational rewards]\label{cor:strong}
For rational rewards the exact values and a pair of uniformly optimal
positional policies can be computed using polynomially many arithmetic
operations and comparisons in $n,m$, with intermediate bit lengths
polynomial in the full input length.
\end{corollary}
\begin{proof}
Positional optimality holds for rational games and their restrictions by
multiplying through by a common denominator. This observation is needed
only for the proof. Apply the Frank--Tardos theorem \cite{ft}
in the bit-output form of \cite[Lemma 5.4]{lp} to
$w\in\Q^m$ with parameter $2n+1$ to obtain integral $\widehat w$ of bit
length polynomial in $m$ and $\log(n+1)$, preserving
\[
 \sgn(q\cdot w)=\sgn(q\cdot\widehat w)
 \qquad(q\in\Z^m,\ \|q\|_1\le2n).
\]
Fix two positional policies and a start. The play has a simple transient
path followed by a simple cycle. The cycle sum determines either infinity
unless it vanishes. In that case the payoff is the minimum prefix sum over
the recurring phases of the first lap. Each such prefix has at most $n-1$
edges. The sign condition preserves the cycle test and every comparison
between two such prefixes, even from different policy pairs.

Thus at each start the order and ties of all positional outcomes are
preserved. Against a fixed policy the other player has a positional
best response by applying positional optimality in the restricted game.
Consequently every uniformly optimal pair for $\widehat w$ is optimal for
$w$. Run Theorem~\ref{thm:main} on $\widehat w$ and evaluate the resulting
pair from each start with the original rewards. The compressed bit
computation takes polynomially many steps in $n,m$. Compression has the
stated arithmetic and bit bounds, and the final sums use at most $n$
input rationals apiece. A rational threshold can now be compared
directly with the value computed on the original rewards.
\end{proof}

\newpage
\section{The formal decision theorem}\label{sec:lean}
The \href{https://github.com/aravindkarthigeyan/total-payoff-lean/tree/5e8dd2845fb412510dc37930066e66fc1b8bfbd7/TotalPayoffLean}{Lean 4.34.1 development} treats the arena
as a covering list of vertices together with nonempty move lists. A move
records its destination and reward. Equal copies of a row are counted
in the input size and have identical effects. A history records previous
sources and rewards, in reverse order, and the present vertex.
For integer scores the objective $\TP\ge k$ is equivalent to eventual
membership in $[k,\infty)$. The test for $\MP\ge0$ requires, for every
positive integer $d$, that $dS_t\ge-t$ eventually. These two integer
predicates are the formal definitions.

\begin{center}
\small
\begin{tabular}{@{}p{.39\linewidth}p{.55\linewidth}@{}}
\toprule
Result & Selected declarations in \texttt{Payoff}\\
\midrule
Bounded certificates and drift & \texttt{cert\_bounded}, \texttt{drift}, \texttt{cert\_mean}\\
Reset and converse & \texttt{reset\_iff}, \texttt{reverse\_iff}, \texttt{no\_zero\_cycle}\\
Positional policies & \texttt{projection}, \texttt{lift\_policy}, \texttt{policy\_iff}\\
Price comparisons & \texttt{Price.total\_sign}, \texttt{Price.scan\_correct}\\
Values and search depth & \texttt{uniform\_values}, \texttt{valueSearch\_correct}\\
Word interpretation & \texttt{Codec.round\_trip}, \texttt{Codec.actual\_length}\\
Program and cost & \texttt{total\_payoff}, \texttt{Codec.encoded\_bound}\\
\bottomrule
\end{tabular}
\end{center}

\topic{One program for all inputs.}
The main declaration is \cname{Payoff.total\_payoff} in
\cname{Complete.lean}. Its conclusion, \cname{Codec.CertifiedDecision},
supplies one fixed finite bit-stack
program $p$ and constants $C,\alpha$. On every bit string the resulting
checker accepts exactly an encoding of a valid winning instance, rejecting
malformed words. On valid inputs it witnesses a halting run of the program
with the concrete answer function. The stack machine is charged for
instructions and all bits exchanged. For a query of length $\ell$ scanning
$r$ outgoing edges the additional charge is
\[
 (\ell+1+(r+1)(H_0+\ell+1))\,(d'+b'+\ell+4)^2 .
\]
Lean proves that the decoded prices are valid, the comparison count is
$r$, and the scaled rewards and comparison terms fit the stated magnitude
width. It bounds the sum of machine and local charges by
\[
 K+2K(30T+K+4)^4,\qquad K=C(11(T+1))^\alpha .
\]
The polynomial-time implementation of input validation, construction,
and arithmetic in Section~\ref{sec:time} is a mathematical simulation
argument. The development does not count the steps of a Turing machine
implementing those operations. Proposition~\ref{prop:explicit},
Proposition~\ref{prop:recover} and Corollary~\ref{cor:strong} also go
beyond the formal statements.

\topic{Execution.}
The standalone file proves the reductions independently of the imported
sign algorithm. Its runnable \cname{Search.winner} and
\cname{Search.exactValue} use monotone integer iteration. On a mean
arena the pass bound is $2NDC$ with $C=2+\max_e|5(N+1)w_e+3|$ and
$D=NC+1$. This depends on numerical reward magnitudes. The polynomial
program is supplied existentially by the external proof.

\topic{Sources and preparation.}
The \href{https://github.com/aravindkarthigeyan/total-payoff-lean}{project repository}
contains the proof sources, audit logs and tests. An AI assistant drafted
this manuscript from the supplied Lean development and the cited literature.

\newpage
\section{Relation to other algorithms}
Positional optimality for total payoff is classical \cite{gz}.
Gawlitza and Seidl \cite{fix} develop a nested fixed-point approach.
The reduction of Brihaye et al.~\cite{total} to min-cost reachability
makes the effect of finitely many low scores explicit. The reset
construction records no count of those visits. Each low arrival forces a
jump in an adjusted score which cannot be undone by later losses.

The two quasipolynomial mean-payoff algorithms \cite{rand,det} use
integer potential comparisons. OpenAI's polynomial method \cite{lp}
and Comin's refinement \cite{comin} recover game information through
discounted fixed points. Here a pair of integer offsets suffices for the
threshold question. There is also a difference in what compression
must preserve. Two starts on a cycle of rewards $+1,-1$ have the same
cycle mean but total payoffs $0$ and $-1$. Comparing the recurring
prefixes in Corollary~\ref{cor:strong} retains this information.

The use of extremal prices in concurrent stochastic games by Asadi
et al.~\cite{asadi} concerns approximation. Our result is exact and
uses deterministic, perfect-information play with a single reward.
It makes no claim for simultaneous moves or probabilistic transitions.

\end{document}